\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{xcolor}
\usepackage{tikz,booktabs,needspace}
\definecolor{ink}{HTML}{16476B}
\usepackage[colorlinks,allcolors=ink]{hyperref}

\newcommand{\PaperTitle}{Rank Gaps for Tensors over Finite Fields with All Flattening Ranks at Most Two}
\newcommand{\VersionDate}{26 December 2026}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={YURI ODAGIRI},pdfsubject={Preprint}}
\title{\fontsize{16}{19}\selectfont\bfseries Rank Gaps for Tensors over Finite Fields\\with All Flattening Ranks at Most Two}
\author{\href{https://orcid.org/0009-0001-2250-1784}{YURI ODAGIRI}}
\date{Preprint \enspace$\cdot$\enspace \VersionDate%
\enspace$\cdot$\enspace\href{https://doi.org/10.5281/zenodo.25648219}{doi:10.5281/zenodo.25648219}%
\enspace$\cdot$\enspace\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\allowdisplaybreaks[1]

\newcommand{\F}{\mathbb F}
\newcommand{\B}{\mathcal B}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\act}{\operatorname{Act}}
\newcommand{\imc}{\eta}
\newcommand{\eps}{\varepsilon}
\newcommand{\Sp}{\mathcal R}
\newcommand{\lean}[1]{\texttt{#1}}
\begin{document}
\maketitle
\vspace{-1em}
\begin{abstract}
When all flattenings of a tensor have rank at most two, which ordinary
ranks can occur? With $d\ge2$ axes of dimensions at least two, every
field admits ranks $0,\ldots,d$. These are all the ranks over any
infinite field. Over $\F_q$ the additional candidates are the ranks
$R_s$ of multiplication of $s-1$ elements of $\F_{q^2}$ over $\F_q$,
for $3\le s\le d$. Each occurs, and the maximum is $R_d$.
The first gap occurs at $d=q+2$, where the only rank above $d$ is
$2q+2$. At every later arity the second largest rank is $R_{d-1}$,
at least three below the maximum. We recover a product in a quadratic
algebra from the flattenings and determine the ranks for each prescribed
set of active axes. The results are formalized in Lean~4.
\end{abstract}

\section{The gap and the spectrum}\label{sec:intro}
Over the field of two elements, a four-axis tensor can have ordinary
rank six while every flattening has rank at most two. Under the same
bounds, rank five is impossible. This holds for every choice of the four
dimensions $n_i\ge2$. Over the complex numbers the same flattening
conditions give precisely the ranks zero through four.

The difference comes from the arithmetic of a quadratic algebra.
The flattenings force a product representation over the ground field.
Depending on the roots of a single quadratic, the product takes place
in a split algebra, in the dual numbers or in a quadratic field.
Only the last case can produce a gap, and even then the ground field
must be finite. We first describe the finite-field spectrum and then
give the criterion over arbitrary fields.

Let $I$ be a finite set of $d\ge2$ axes, $n_i\ge2$ for $i\in I$,
and $F=\F_q$ unless otherwise specified. Write $T(x)$ for the entries
of a tensor over $F$, with $x=(x_i)_{i\in I}$ and $0\le x_i<n_i$.
Its ordinary rank $\rho(T)$ is the minimum length $r$ of an expression
\begin{equation}\label{eq:cp}
  T(x)=\sum_{h=1}^r c_h\prod_{i\in I} f_{hi}(x_i),\qquad c_h,f_{hi}(x_i)\in F .
\end{equation}
A coordinate expansion gives a finite expression, and one factor in
each term can absorb $c_h$. The empty sum has rank zero.
For $J\subseteq I$, put the indices in $J$ on the rows and the
others on the columns. Denote the resulting matrix rank by $r_J(T)$.
We study
\begin{equation}\label{eq:bounded}
 \B=\{T:r_J(T)\le2\text{ for every }J\subseteq I\},\qquad
 \Sp=\{\rho(T):T\in\B\}.
\end{equation}
An axis $i$ is \emph{active} if $r_{\{i\}}(T)\ge2$.
Write $\act(T)$ for this set and $\Sp(S)$ for the ranks in $\B$
with $\act(T)=S$.

For a quadratic extension $K/F$ and a nonzero $F$-linear functional
$\lambda:K\to F$, put
\begin{equation}\label{eq:R}
 R_s=\rk_F\big((x_1,\ldots,x_s)\longmapsto\lambda(x_1\cdots x_s)\big)
 \qquad(s\ge1).
\end{equation}
Here terms are products of $s$ linear forms, with no symmetry required.
Dualizing the output identifies $R_s$ with the rank of multiplication
of $s-1$ inputs for $s\ge2$ \cite[Proposition~2.2]{M}.
Section~\ref{sec:types} explains independence of the choices.

\begin{theorem}[Rank spectrum]\label{thm:spectrum}
For any prescribed $S\subseteq I$ with $s=|S|$,
\begin{equation}\label{eq:fixed}
 \Sp(S)=
 \begin{cases}
 \{0,1\}&s=0,\\
 \varnothing&s=1,\\
 \{2,s,R_s\}&s\ge2.
 \end{cases}
\end{equation}
Consequently
\[
 \Sp=\{0,1,\ldots,d\}\cup\{R_s:3\le s\le d\},
 \qquad \max\Sp=R_d .
\]
Every rank above $d$ determines the number of active axes uniquely.
\end{theorem}

\begin{theorem}[First gap and subsequent gaps]\label{thm:gap}
The spectrum contains every integer from zero to its maximum
if and only if $d\le q+1$. In that range it is $\{0,\ldots,d\}$.
At $d=q+2$,
\begin{equation}\label{eq:gap}
 \Sp=\{0,1,\ldots,q+2\}\cup\{2q+2\},\qquad
 \Sp(I)=\{2,q+2,2q+2\}.
\end{equation}
For $d\ge q+3$, the second largest rank is $R_{d-1}$ and
\[
               d<R_{d-1}\le R_d-3 .
\]
\end{theorem}

Larger values of $R_s$ remain parameters in Theorem~\ref{thm:spectrum}.
The criterion for a gap needs none of them. Call a nonnegative integer
a \emph{gap} if it is missing from $\Sp$ and some larger integer belongs
to $\Sp$. We refer here to the spectrum without a restriction on active axes.

\begin{theorem}[Field criterion]\label{thm:fields}
For any field $F$, $d\ge1$ and all $n_i\ge2$, the spectrum has a gap
if and only if $F$ is finite and $d\ge |F|+2$.
Over every infinite field,
\[
 \Sp=\{0,1,\ldots,d\},\qquad \Sp(S)=\{2,s\}\quad (s=|S|\ge2).
\]
The cases $s=0,1$ are as in~\eqref{eq:fixed}.
\end{theorem}

\paragraph{Relation to earlier work.}
For complex tensors, Landsberg and Manivel \cite[Theorem~5.1]{LM}
identify the projective locus of the flattening conditions with the
second secant variety of the Segre variety.
Ballico and Bernardi \cite[Theorem~1 and Corollary~1]{BB}
describe ranks there over an algebraically closed field of
characteristic zero, including the ranks on tangent spaces.
For comparison, over any algebraically closed field the two
possibilities for the algebra are $F\times F$ and
$F[\eps]/(\eps^2)$. They give the familiar secant and tangent
expressions. The former adds two products, while the coefficient of
$\eps$ in the latter is the sum obtained by varying one factor at a
time. Here $\eps$ is nilpotent and the algebra has a unit.
If an irreducible quadratic exists, multiplication in the resulting
field adds another case. Over an infinite field interpolation keeps
its rank at $s$ for every $s$. The arithmetic gap in
Theorem~\ref{thm:fields} arises when this last rank jumps over a
finite field. Our argument uses tensor entries over $F$ throughout,
in every characteristic.

Bremner and Stavrou \cite[\S4.1]{BS} computed the rank distribution of
\emph{all} binary $2\times2\times2\times2$ arrays, including arrays of
both ranks five and six. Equation~\eqref{eq:gap} separates these two
ranks under the flattening bounds. In the arithmetic part we use
theorems from \cite{M} about a particular family of multiplication
tensors. Here we recover that family, together with
two elementary cases, from the flattening conditions alone.
A second companion paper \cite{C} determines which lists of cuts enforce
the bounds. Section~\ref{sec:tests} relates those tests to the rank spectrum.

\clearpage
\section{From cuts to a quadratic algebra}\label{sec:model}
In this section $F$ is any field. Let $A_{a,b}$ be the commutative algebra with basis $1,\omega$
over $F$ with $\omega^2=a+b\omega$. Write
$\imc(u+v\omega)=v$. The following description keeps every original
coordinate, including axes on which the tensor has rank one.

\begin{theorem}[Product representation]\label{thm:normal}
A tensor belongs to $\B$ if and only if, for some $a,b\in F$ and
tables $f_i:\{0,\ldots,n_i-1\}\to A_{a,b}$,
\begin{equation}\label{eq:model}
             T(x)=\imc\left(\prod_{i\in I} f_i(x_i)\right).
\end{equation}
\end{theorem}

The reverse implication holds with any two-dimensional commutative
$F$-algebra $A$ and any linear functional $L$ in place of $\imc$.
For a cut, write the two partial products as $U$ and $V$.
In a basis $e_0,e_1$, write $U=u_0 e_0+u_1 e_1$. Then
$L(UV)=u_0 L(e_0 V)+u_1 L(e_1 V)$ is a sum of two outer products.

The forward implication starts with an active axis.
Lemma~\ref{lem:shorten} finds an invertible two-axis slice after reversible
slice additions. This slice lets us recover all remaining coordinates
by matrices in one plane (Lemma~\ref{lem:transfer}). Lemma~\ref{lem:cyclic}
turns those matrices into multiplication in a single algebra.

Suppose $i$ is active.
Fix two values $p,p'$ on this axis and put
\[
     u(x)=\big(T(x[i\gets p]),T(x[i\gets p'])\big)^{\mathsf T}.
\]
The notation $x[i\gets p]$ replaces just that entry in the tuple.
Some $p,p'$ and contexts $x,y$ give independent columns $u(x),u(y)$.
Indeed, if all such determinants vanish, any nonzero entry provides a
rank-one factorization of the singleton flattening by cross multiplication.

\begin{lemma}[Shortening the column pair]\label{lem:shorten}
It suffices to prove~\eqref{eq:model} when two independent columns
differ, outside $i$, on just one axis $j$.
\end{lemma}
\begin{proof}
Induct on the number of coordinates outside $i$ allowed to differ.
No independent pair agrees everywhere there. Choose a differing $k\ne i$
and abbreviate
\[
 X=u(x),\quad Y=u(y),\quad
 U=u(x[k\gets y_k]),\quad V=u(y[k\gets x_k]).
\]
If $U,Y$ or $X,V$ are independent, the pair agrees at $k$ and we can
induct. If $X,U$ are independent we have the desired two-axis slice.
These choices are shown in Figure~\ref{fig:shorten}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm, every node/.style={font=\small}]
\node at (0,1.55) {other indices};
\node at (2.05,1.55) {value $x_k$};
\node at (4.25,1.55) {value $y_k$};
\node at (0,.75) {from $x$};
\node at (0,-.42) {from $y$};
\draw[gray] (1.16,1.15)--(5.08,1.15);
\node (X) at (2.05,.75) {$X$};
\node (V) at (2.05,-.42) {$V$};
\node (U) at (4.25,.75) {$U$};
\node (Y) at (4.25,-.42) {$Y$};
\draw[very thick,ink] (X)--(V) (U)--(Y);
\draw[densely dashed] (X)--(U);
\draw[->,thick] (5.1,.2)--(7.8,.2) node[midway,above] {add right};
\node at (6.45,-.1) {to left};
\node at (8.95,1.55) {value $x_k$};
\draw[gray] (8,1.15)--(9.9,1.15);
\node (XU) at (8.95,.75) {$X+U$};
\node (VY) at (8.95,-.42) {$V+Y$};
\draw[very thick,ink] (XU)--(VY);
\end{tikzpicture}
\caption{Each letter denotes a two-entry column, with $X,Y$ independent. A solid segment joins
columns agreeing at $k$. An independent pair along the dashed segment
provides a pivot directly. If none of the three marked pairs on the
left is independent, the solid pair on the right is independent.}
\label{fig:shorten}
\end{figure}

In the remaining case write $[X,Y]$ for the determinant.
The identity
\[
 [X,Y][U,V]=[Y,V][X,U]+[U,Y][X,V]
\]
gives $[U,V]=0$. Add the $y_k$ slice to the $x_k$ slice.
The new pair at $x$ and $y[k\gets x_k]$ has determinant
$[X+U,V+Y]=[X,Y]\ne0$. It agrees at $k$.
The addition acts on rows or columns of every flattening, so all
bounds persist. Induct on this tensor and recover the original
presentation by subtracting $f_k(y_k)$ from $f_k(x_k)$.
This last step uses linearity of multiplication and of $\imc$.
\end{proof}

\begin{lemma}[Transfer matrices]\label{lem:transfer}
Suppose $T\in\B$, the columns $u(z),u(y)$ are independent and
$z,y$ differ only at $j$ outside $i$. Put $D=I\setminus\{i,j\}$.
For each $k\in D$ there are two-by-two matrices $M_k(v)$ satisfying
\begin{equation}\label{eq:transfer}
 u(x)=M_k(x_k)\,u(x[k\gets z_k]).
\end{equation}
All these matrices belong to $\langle \mathrm{Id},H\rangle_F$ for a single
nonscalar matrix $H$.
There is a row $L(v)$ for each value on $i$ such that $T(x)=L(x_i)u(x)$.
\end{lemma}
\begin{proof}
To measure the effect of changing the other axes, use the two
independent columns as a reference frame. Let $P=[u(z)\ \ u(y)]$.
For a middle assignment $w$ on $D$, put
\[
 M(w)=[u(z[D\gets w])\ \ u(y[D\gets w])]P^{-1}.
\]
Thus $M(z_D)=\mathrm{Id}$. On the cut $D\mid\{i,j\}$ each $M(w)$ depends
linearly on the row indexed by $w$. The row space has dimension
at most two. Explicitly, if some $M(w_0)$ is nonscalar, the
rows at $z_D,w_0$ are independent and span all rows. Take
$H=M(w_0)$. If every matrix is scalar, take $H=\operatorname{diag}(0,1)$.

Set $M_k(v)=M(z_D[k\gets v])$. On the cut $\{i,k\}$ the two rows at
$(p,z_k),(p',z_k)$ form a basis for the row space, as witnessed by $P$.
Express the two rows at $(p,v),(p',v)$ in that basis.
Reading the coefficients on the same pair of columns gives $M_k(v)$.
Reading the identity on an arbitrary column gives~\eqref{eq:transfer}.
On the cut $\{i\}$ the identical interpolation using $p,p'$ expresses
each row $v$ by coefficients $L(v)$. All interpolation here uses just
a nonzero two-by-two determinant and vanishing three-by-three minors.
\end{proof}

\begin{lemma}[One algebra for all axes]\label{lem:cyclic}
For a nonscalar $H$ there are $a,b\in F$ and an $F$-linear map
$\phi:F^2\to A_{a,b}$ such that each $M=r\,\mathrm{Id}+sH$ satisfies
$\phi(Mv)=(r+s\omega)\phi(v)$. For every row $L$ there is an
$l\in A_{a,b}$ with $Lv=\imc(l\phi(v))$ for all $v$.
\end{lemma}
\begin{proof}
Choose a row $p$ with $p,pH$ independent. If both coordinate rows
fail, $H$ is diagonal, and failure of their sum would force equal
diagonal entries. Put $a=-\det H$ and $b=\operatorname{tr}H$.
We want $\imc(\phi(v))=pv$ and $\imc(\omega\phi(v))=pHv$ so that
multiplication reproduces both rows. Since $\omega^2=a+b\omega$,
the required constant term is $pHv-bpv$. Thus set
\[
            \phi(v)=(pHv-bpv)+(pv)\omega .
\]
This map is linear. Substituting $H^2=a\,\mathrm{Id}+bH$ gives
$\phi(Hv)=\omega\phi(v)$.
For $l=l_0+l_1\omega$ one has
$\imc(l\phi(v))=l_0pv+l_1pHv$, so take the coefficients of $L$
in the chosen row basis.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:normal}]
For $k\in D$, take $f_k(x_k)$ to be the multiplier in
Lemma~\ref{lem:cyclic} corresponding to $M_k(x_k)$.
Equation~\eqref{eq:transfer} removes each middle coordinate in turn.
After all removals the column depends only on $x_j$, so take
$f_j(x_j)=\phi(u(z[j\gets x_j]))$. For $f_i(x_i)$ take the element
representing $L(x_i)$. This gives~\eqref{eq:model}, also when $D$
is empty. Lemma~\ref{lem:shorten} returns the tables in the original
coordinates. If there is no active axis, the next lemma gives rank at
most one. A single product can be represented by multiplying one factor
by $\omega$ and taking all others in $F$. Since $\imc(1)=0$, constant tables equal to $1$
give the zero tensor.
\end{proof}

\section{Recovering ordinary rank}\label{sec:rank}
Still over an arbitrary field, we justify both directions of the passage between coordinate
tables and multilinear forms. This is needed even when the ambient
dimensions exceed two.

\begin{lemma}[Inactive factors]\label{lem:cp}
Let $T\ne0$ and choose $z$ with $T(z)\ne0$. For $S=\act(T)$,
\begin{equation}\label{eq:peel}
 T(x)=\left(\prod_{i\notin S}w_i(x_i)\right)
 T(x[I\setminus S\gets z_{I\setminus S}]),\qquad
 w_i(v)=\frac{T(z[i\gets v])}{T(z)}.
\end{equation}
If $S$ is empty the rank is one. Otherwise $|S|\ge2$ and $\rho(T)\ge2$.
\end{lemma}
\begin{proof}
Cross multiplication on the singleton cut of an inactive axis
gives $T(x)=w_i(x_i)T(x[i\gets z_i])$. Repeat for the remaining
inactive axes. If $|S|\le1$, equation~\eqref{eq:peel} is a single
product, and all singleton cuts have rank at most one.
\end{proof}

For $T\in\B$ nonzero, insert~\eqref{eq:model} into~\eqref{eq:peel}.
Absorb the fixed product outside $S$ into a functional
$L(v)=\imc((\prod_{i\notin S}f_i(z_i))v)$. Then
\begin{equation}\label{eq:chart}
 T(x)=\left(\prod_{i\notin S}w_i(x_i)\right)
           L\left(\prod_{i\in S}f_i(x_i)\right),\qquad L\ne0 .
\end{equation}
For every $i\in S$, two values of $f_i$ form a basis of $A_{a,b}$.
Indeed, take a nonzero minor in that singleton cut.
A zero value or a proportional pair of values in the two selected rows
would make that determinant vanish.

\begin{lemma}[Two directions of rank transfer]\label{lem:restriction}
In~\eqref{eq:chart} suppose $S$ is nonempty, $w_i(z_i)=1$ and each
$f_i$ for $i\in S$ contains a basis of the two-dimensional algebra $A$.
Then $\rho(T)$ equals the ordinary rank of the $s$-linear form
\[
  (v_1,\ldots,v_s)\longmapsto L(v_1\cdots v_s),\qquad v_i\in A,
  \qquad s=|S|.
\]
\end{lemma}
\begin{proof}
A formula for the form gives a coordinate expression of the same length
by substitution and insertion of the outside factors. Conversely, in
a coordinate expression fix all outside indices at $z_i$. On each
selected axis retain the two indices giving its basis. Extend the two
values of each retained factor to a linear functional on that basis.
The resulting formula agrees on every tuple of basis elements, hence
everywhere by multilinearity. Scalar coefficients can be put into
the first selected axis.
\end{proof}

\section{The three cases and their realization}\label{sec:types}
Suppose $s\ge2$ in~\eqref{eq:chart}. We use the ordinary rank of
the product form in Lemma~\ref{lem:restriction} and the lower bound
two from Lemma~\ref{lem:cp}.

\begin{proposition}\label{lem:types}
For $F=\F_q$ the rank in~\eqref{eq:chart} is given by the following
table for $A=A_{a,b}$ and $S=\act(T)$.
\begin{center}
\begin{tabular}{@{}lc@{}}
\toprule
Roots in $F$ of $Z^2-bZ-a$ & $\rho(T)$\\
\midrule
Two distinct roots & $2$\\
One double root & $s$\\
No root & $R_s$\\
\bottomrule
\end{tabular}
\end{center}
\end{proposition}
\begin{proof}
For a root $z$, evaluation $E_z(u+v\omega)=u+vz$ is multiplicative.
With distinct roots $z,w$, every $x$ has the expression
\[
 x=E_z(x)\frac{\omega-w}{z-w}+E_w(x)\frac{\omega-z}{w-z}.
\]
Apply $L$ to this identity for $x=\prod_i v_i$ to get two terms.

For a double root $z$ we have $b=2z$ and $\eps=\omega-z$
satisfies $\eps^2=0$. Write $x=E_z(x)+\imc(x)\eps$. If $L(\eps)=0$
the product form has rank at most one. Otherwise the identity
\[
       L(xy)=E_z(x)L(y)+L(\eps)\imc(x)E_z(y)
\]
gives a formula of length $s$ by induction from length one.
The next lemma gives the matching lower bound.

With no root, $A_{a,b}$ is a quadratic field over $F$. Any two such
fields are isomorphic over $F$, since both are splitting fields of
$X^{q^2}-X$. Transporting factors by the isomorphism and its inverse
preserves all formula lengths. Over one field, nonzero functionals give
the same lengths by \cite[Proposition~3.1]{M}. Thus the rank is $R_s$.
For completeness, a quadratic extension exists in every characteristic.
The map $x\mapsto x^2-x$ has the same value at $0$ and $1$, so on $F$
it misses some $a$. Take $b=1$ with this $a$.
\end{proof}

\begin{lemma}[A square-zero lower bound]\label{lem:dual}
Let $A$ be a commutative unital $F$-algebra and $L:A\to F$ linear.
If $\eps^2=0$, $L(\eps)\ne0$ and $s\ge1$, every finite expression
of $L(v_1\cdots v_s)$ as a sum of products of linear forms, one per variable,
has at least $s$ terms.
\end{lemma}
\begin{proof}
The one-variable assertion follows by evaluation at $\eps$.
For $s>1$, evaluate any formula at $(\eps,1,\ldots,1)$.
Some first factor $\alpha$ has $\alpha(\eps)\ne0$.
Substitute $u=1-(\alpha(1)/\alpha(\eps))\eps$ for the first input.
This eliminates the chosen term. The remaining formula represents the
product form for $L'(x)=L(ux)$ in $s-1$ variables. Since $u\eps=\eps$,
the induction hypothesis applies to $L'$, proving the bound.
\end{proof}

\begin{lemma}[Realization on a prescribed set]\label{lem:witness}
For each $S$ of size $s\ge2$ the ranks $2,s,R_s$ are attained
with exactly $S$ active.
\end{lemma}
\begin{proof}
Take $A=A_{0,1}$, $A_{0,0}$ or $K$, respectively.
Choose a basis $1,\theta$ and take $L(1)=0$, $L(\theta)=1$.
On each selected axis put $\theta$ at index $1$ and $1$ at every
other index. On the remaining axes use the constant $1$. Apply $L$
to the product of these tables. The proof of the reverse implication
in Theorem~\ref{thm:normal} puts the tensor in $\B$.
Two different selected axes, with all other indices fixed at zero,
give the slice
\[
                \begin{pmatrix}0&1\\1&L(\theta^2)\end{pmatrix}.
\]
Thus every selected axis is active. The tensor is independent of
every outside index. The rank calculations above now apply, using
Lemma~\ref{lem:restriction} directly for $K$.
\end{proof}

\section{Arithmetic of the spectrum}\label{sec:arithmetic}
For clarity, the numerical inputs from \cite[Theorems~4.1, 8.5, 12.3
and Proposition~14.1]{M} are
\begin{align}
 R_s&\ge s,\qquad
 R_{s+1}\ge R_s+\lceil R_s/q\rceil \qquad(s\ge1),\label{eq:growth}\\
 R_s&=s\quad(1\le s\le q+1),\qquad R_{q+2}=2(q+1).\label{eq:jump}
\end{align}
For the first inequality compare also the division-algebra lower bound
of Bl\"aser, Mayer and Shringi \cite[Lemma~7]{BMS}, applied to $s-1$
multiplication inputs for $s\ge2$. The proof checked here imports
the multiplication results directly from the Lean development of \cite{M}.

\paragraph{Why does the rank double?}
For $s\ge2$, write each of the $s-1$ factors in the multiplication problem as
$a_i+b_i\theta$ in a basis $1,\theta$ of $K$. Their product is
$P(\theta)$ for $P(X)=\prod_i(a_i+b_iX)$. Evaluations at $s-1$
distinct field elements and the coefficient $\prod_i b_i$ of $X^{s-1}$
give $s$ products of linear forms. Interpolation recovers $P$ from
these data \cite[Proposition~8.2]{M}. The projective line over $\F_q$
provides exactly $q+1$ points, counting infinity. At $s=q+2$ this
construction runs out of points. Expanding the extra factor in the
basis still gives an upper bound of $2(q+1)$ \cite[Corollary~2.5]{M}.

The matching lower bound has to cover every decomposition. Here is
the argument behind \cite[Proposition~9.7, Lemmas~9.8 and~12.1,
Theorem~12.2]{M}. In a shortest formula of length $N$ for~\eqref{eq:R},
write the linear forms on axis $i$ as multiples of $x+z_i(j)x^q$,
where $j$ indexes the terms. For a set $U$ of axes let $h(U)$ be
the dimension over $K$ of the span in $K^N$ of the coordinatewise
products $\prod_{i\in V} z_i$ for $V\subseteq U$. Expanding the
formula in $x_i,x_i^q$ gives zero weighted sum for every nonempty
proper subset of axes, with weights given by the products of the
nonzero multipliers. Hence for a nontrivial split $U,U^c$ the two spans become
orthogonal under a nondegenerate weighted pairing upon omitting the
generator for $V=U$ on the first side and that for $V=\varnothing$
on the second. Thus $h(U)+h(U^c)\le N+2$. The key step in \cite{M}
uses the kernel directions of the forms to find, for $s\ge q+2$,
a split with $h(U)\ge2|U|$ and $h(U^c)\ge2|U^c|$. It follows that
$N\ge2s-2$, exactly the upper bound at $s=q+2$.

\begin{proof}[Proof of Theorem~\ref{thm:spectrum}]
The zero tensor and the constant one tensor give $\Sp(\varnothing)$
by Lemma~\ref{lem:cp}. That lemma rules out one active axis.
Proposition~\ref{lem:types} and Lemma~\ref{lem:witness} give both
inclusions for every other $S$. Taking the union gives the stated
spectrum, since $R_2=2$. By~\eqref{eq:growth}, $R_s$ increases strictly
and $R_d\ge d$. Therefore $R_d$ is the maximum. A rank greater than $d$
must be $R_s$ with $s=|\act(T)|$, and strict increase determines $s$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gap}]
Equation~\eqref{eq:jump} gives the initial interval and the two
spectra at $d=q+2$. The integers $q+3,\ldots,2q+1$ are missing there.
In particular for $q=2$, $d=4$, the spectrum is
$\{0,1,2,3,4,6\}$, with $\{2,4,6\}$ at full support.

For $s\ge q+2$ we have $R_s\ge2(q+1)>2q$, so~\eqref{eq:growth}
increases $R_s$ by at least three at each step. For $d=q+3+j$,
$j\ge0$, this gives $R_{d-1}\ge 2(q+1)+3j>d$.
It follows from Theorem~\ref{thm:spectrum} that $R_{d-1}$ is
the largest rank strictly below $R_d$. In particular a gap persists
at every later arity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fields}]
For $d=1$ every flattening has only one row or one column, so its
rank is at most one. Thus $\act(T)=\varnothing$ even for a nonzero
vector, and $\Sp=\{0,1\}$. For $d\ge2$ the finite-field
assertion follows from Theorem~\ref{thm:gap}. Suppose now that
$F$ is infinite. For $s\ge2$ the first two computations in
Proposition~\ref{lem:types} work unchanged. If the quadratic has no
root, use $K=A_{a,b}$ itself and the nonzero functional in~\eqref{eq:chart}.
For every finite $s$ we can choose $s-1$ distinct interpolation nodes.
The resulting upper bound $s$ is sharp by
\cite[Corollary~8.3]{M}. Thus the only ranks on $S$ are $2,s$,
and the first two constructions of Lemma~\ref{lem:witness}
realize both. Lemma~\ref{lem:cp} deals with $s=0,1$ as before.
Taking the union over $S$ proves the assertion.

In particular this applies to every field over which all quadratics
split, including algebraically closed fields. Indeed, on a finite field
the map $x\mapsto x^2-x$ misses a value, as in the proof of
Proposition~\ref{lem:types}.
\end{proof}

\section{Testing a list of cuts}\label{sec:tests}
The definition of $\B$ ranges over $2^d$ Boolean cuts. Reversal
transposes the matrix, and the constant cuts have rank at most one.
This leaves $2^{d-1}-1$ nontrivial cuts up to reversal, one for each
nonempty subset of axes away from a fixed axis. For $d\ge4$, a list
of logarithmic length already suffices to preserve the entire
spectrum. We first recall which lists work.

A tensor passes a list of cuts when its flattening rank on each listed
cut is at most two. For axes $i,j$ let $D_{ij}$ be the set of positions
in the list at which the cut separates $i$ from $j$. Consider
\begin{align}
 D_{ij}\cap D_{kl}&\ne\varnothing
    &&\text{for distinct }i,j,k,l,\tag{W}\label{eq:W}\\
 D_{ij}\cap D_{ik}&\ne\varnothing
    &&\text{for distinct }i,j,k\text{ with }n_i\ge3.\tag{T}\label{eq:T}
\end{align}

\begin{corollary}\label{cor:tests}
Let $F$ be any field, $d\ge4$ and $n_i\ge2$ for all $i$.
A list gives exactly $\B$ as its set of passing tensors if and only
if it satisfies \eqref{eq:W} and \eqref{eq:T}. Theorems~\ref{thm:spectrum}--\ref{thm:fields}
then hold for passing tensors over their respective fields.

Under \eqref{eq:W} alone, for each prescribed $S\subseteq I$ with
$s=|S|\ge4$, the ranks of passing tensors with $\act(T)=S$ form
exactly $\Sp(S)$. This is $\{2,s\}$ over an infinite field and
$\{2,s,R_s\}$ over $\F_q$. In particular, over $\F_q$ at $d=q+2$
the ranks with all axes active are $2,q+2,2q+2$.
\end{corollary}
\begin{proof}
The equivalence follows from \cite[Theorem~1.1]{C}. Under~\eqref{eq:W}, any
passing tensor with at least four active axes belongs to $\B$ by
\cite[Proposition~5.2]{C}. Conversely every tensor in $\B$ passes.
For $\act(T)=S$ with $|S|\ge4$, the two sets of tensors thus coincide. Apply
Theorems~\ref{thm:fields} and~\ref{thm:spectrum}, then~\eqref{eq:gap} since $q+2\ge4$.
\end{proof}

\begin{corollary}[One list for every field]\label{cor:uniform}
For $d\ge4$ one can choose a list of $5\lceil\log_2 d\rceil-2$
nonconstant cuts, allowing repetitions, before specifying $F$ or
the dimensions $n_i\ge2$. The passing tensors have exactly the same
ranks as $\B$, also for every prescribed active set. Their unrestricted
spectrum has a gap exactly when $F$ is finite and $d\ge |F|+2$.
\end{corollary}
\begin{proof}
The list of \cite[Theorem~1.3]{C} gives $\B$ for every such
choice. Apply Corollary~\ref{cor:tests} and Theorem~\ref{thm:fields}.
\end{proof}

\section{Formal verification}\label{sec:lean}
The repository is
\href{https://github.com/ixixi/flattening-rank-spectrum}{\texttt{ixixi/flattening-rank-spectrum}}.
The formalization uses Lean~4.35.0 and Mathlib revision \lean{56a005855ea1}.
It includes the required source modules from \cite{M,C}.
In \lean{FlatteningRankSpectrum}, \lean{Bounded} quantifies over all
Boolean cuts of a coordinate tensor. The function \lean{ordinary}
takes the minimum length in~\eqref{eq:cp}, after proving existence.
The predicate \mbox{\lean{Occurs F n r}} means that some tensor in $\B$
has rank $r$. The predicate \mbox{\lean{Attains F n S r}} also prescribes
its active set.
For example, \lean{fixed\_axes\_iff} gives
\[
 \lean{Attains}\ F\ n\ S\ r\ \longleftrightarrow\
 (s=0\land r\le1)\ \lor\
 (2\le s\land (r=2\lor r=s\lor r=\lean{R}\ \lambda\ s)),
\]
where $s=|S|$. Its hypotheses are a finite base field, a quadratic
field extension, a nonzero functional and $n_i\ge2$.
The declaration \lean{boundary} constructs the required extension
internally, leaving only the base field, format and $d=q+2$ as inputs
to~\eqref{eq:gap}.

\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Result & Selected declarations\\
\midrule
Theorem~\ref{thm:normal} &
  \lean{shorten}, \lean{plane\_model}, \lean{Pivot.model}, \lean{model\_iff}\\
Lemma~\ref{lem:restriction} &
  \lean{extend}, \lean{Chart.upper}, \lean{Chart.lower}\\
Proposition~\ref{lem:types} &
  \lean{classification}, \lean{R\_canonical}\\
Lemma~\ref{lem:witness} &
  \lean{attain\_two}, \lean{attain\_count}, \lean{attain\_field}\\
Theorem~\ref{thm:spectrum} &
  \lean{fixed\_axes\_iff}, \lean{spectrum}, \lean{maximum}, \lean{determines\_count}\\
Theorem~\ref{thm:gap} &
  \lean{boundary}, \lean{binary}, \lean{runner\_up}, \lean{interval\_iff}\\
Theorem~\ref{thm:fields} &
  \lean{fixed\_axes\_infinite}, \lean{spectrum\_infinite}, \lean{hasGap\_iff}\\
Corollary~\ref{cor:tests}, \eqref{eq:W} and \eqref{eq:T} &
  \lean{tests}, \lean{passing\_spectrum}\\
Corollary~\ref{cor:tests}, \eqref{eq:W} alone &
  \lean{passing\_active}, \lean{passing\_boundary}\\
Corollary~\ref{cor:uniform} &
  \lean{all\_cuts}, \lean{uniform\_tests}\\
\bottomrule
\end{tabular}
\end{center}
After \lean{lake build}, run \lean{lake env lean checks/Verify.lean}
to inspect the types and axiom dependencies. For the main results
\lean{\#print axioms} reports \lean{propext}, \lean{Classical.choice}
and \lean{Quot.sound}. No enumeration or external rank computation
enters the proofs.

\paragraph{Conclusion.}
The flattening bounds force a product in a two-dimensional algebra.
Ranks above the number of axes require a quadratic field extension
of a finite field. Each further exact multiplication rank would
determine a new maximum and the complete numerical spectrum at that
arity if the preceding ranks were also known.

\paragraph{Acknowledgments and AI assistance.}
The author thanks the contributors to Lean and Mathlib.
AI-assisted research notes proposed connecting the two companion
results. OpenAI Codex (GPT-6.3 Astra) developed the coordinate proof and
the subsequent gap analysis, formalized the results, prepared the
manuscript and figure, and assisted with literature checks and verification.


\begin{thebibliography}{9}\small\raggedright\setlength{\itemsep}{1pt}
\item[] For works with an arXiv link, section, theorem and corollary
numbers refer to the indicated arXiv version.
\bibitem{BB} E.~Ballico and A.~Bernardi,
\emph{Tensor ranks on tangent developable of Segre varieties},
\href{https://doi.org/10.1080/03081087.2012.716430}{Linear and Multilinear Algebra
\textbf{61} (2013), 881--894}.
Preprint \href{https://arxiv.org/abs/1210.7976v2}{arXiv:1210.7976v2} (2012).

\bibitem{BMS} M.~Bl\"aser, H.~Mayer and D.~Shringi,
\emph{On the multilinear complexity of associative algebras},
STACS 2023, LIPIcs \textbf{254} (2023), 12:1--12:18.
\href{https://doi.org/10.4230/LIPIcs.STACS.2023.12}{doi:10.4230/LIPIcs.STACS.2023.12}.

\bibitem{BS} M.~R.~Bremner and S.~G.~Stavrou,
\emph{Ranks of 0-1 arrays of size $2\times2\times2$ and $2\times2\times2\times2$},
preprint \href{https://arxiv.org/abs/1112.0298v1}{arXiv:1112.0298v1} (2011).
See also the same authors, \emph{Canonical forms of $2\times2\times2$ and
$2\times2\times2\times2$ arrays over $\F_2$ and $\F_3$},
\href{https://doi.org/10.1080/03081087.2012.721362}{Linear and Multilinear Algebra
\textbf{61} (2013), 986--997}.

\bibitem{LM} J.~M.~Landsberg and L.~Manivel,
\emph{On the ideals of secant varieties of Segre varieties},
\href{https://doi.org/10.1007/s10208-003-0115-9}{Foundations of Computational Mathematics
\textbf{4} (2004), 397--422}.
Preprint \href{https://arxiv.org/abs/math/0311388v1}{arXiv:math/0311388v1} (2003).

\bibitem{M} Y.~Odagiri,
\emph{Optimal Multiplication Formulas in Field Extensions and Rank Doubling
over Finite Fields}, companion preprint, 26 December 2026.
\href{https://hexagonmath.org/2612.08207v1}{Hexagon 2612.08207v1},
\href{https://doi.org/10.5281/zenodo.25648231}{doi:10.5281/zenodo.25648231}.

\bibitem{C} Y.~Odagiri,
\emph{Testing All Tensor Flattenings for Rank at Most Two with
Logarithmically Many Cuts}, companion preprint, 26 December 2026.
\href{https://hexagonmath.org/2612.08203v1}{Hexagon 2612.08203v1},
\href{https://doi.org/10.5281/zenodo.25648240}{doi:10.5281/zenodo.25648240}.
\end{thebibliography}
\end{document}